\documentclass[10pt,reqno]{amsart}

\ifdefined\XeTeXversion
\else
  \usepackage[T1]{fontenc}
  \usepackage[utf8]{inputenc}
  \usepackage{lmodern}
\fi
\usepackage{amsmath,amssymb,amsthm,mathtools,mathrsfs}
\usepackage{cite}
\usepackage{enumerate}
\ifdefined\XeTeXversion
\else
  \usepackage{microtype}
\fi
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue,
pdftitle={The uniform and metric approximation properties under renorming}]{hyperref}
\numberwithin{equation}{section}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\theoremstyle{remark}

\theoremstyle{plain}

\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\K}{\mathbb K}
\newcommand{\N}{\mathbb N}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\Id}{\mathrm{Id}}
\newcommand{\fin}{\mathcal F}

\title[Approximation properties under renorming]{The uniform and metric approximation properties under renorming}

\author[Longfa Sun]{Longfa Sun}
\address[L. Sun]{Hebei Key Laboratory of Physics and Energy Technology, School of Mathematics and Physics, North China Electric Power University, Baoding 071003, China}
\email{sun.longfa@ncepu.edu.cn}

\author[Zhenguo Wei]{Zhenguo Wei}
\address[Z. Wei]{School of Mathematics and Statistics, Wuhan University, Wuhan 430070, Hubei, China}
\email{zhenguo.wei@whu.edu.cn}

\author[Hao Zhang]{Hao Zhang}
\address[H. Zhang]{Instituto de Ciencias Matem\'{a}ticas, Consejo Superior de Investigaciones Cient\'{i}ficas, C/ Nicol\'{a}s Cabrera 13--15, 28049 Madrid, Spain}
\email{hao.zhang@icmat.es}

\author[Bentuo Zheng]{Bentuo Zheng}
\address[B. Zheng]{School of Mathematical Sciences, Hebei Normal University, Shijiazhuang 050016, China}
\email{bentuo@gmail.com}

\thanks{This work was supported by the Fundamental Research Funds for the Central Universities (Grant No.~2025MS178).}

\date{}
\expandafter\providecommand\csname subjclassname@2020\endcsname{\textup{2020} Mathematics Subject Classification}

\begin{document}

\begin{abstract}
We construct a nonseparable Banach space $X$ with the uniform approximation property such that $X$ fails the metric approximation property in every equivalent norm. The construction works over both $\mathbb R$ and $\mathbb C$. This answers Question~4 of Kim and Zheng in the negative. If $\beta(F)$ denotes the optimal bounded approximation constant of $F$, then
\[
\min_{N\sim\norm{\cdot}}\beta((X,N))=\beta(X)=\beta(E)>1,
\]
where $E$ is a dual space isomorphic to $\ell_\infty(\N)$. The space $E$ itself admits an equivalent norm with the metric approximation property. We arrange isometric copies of $E$ on trees of arbitrarily large finite height. If an equivalent norm lowered the approximation constant, its supremum over certain unit vectors would grow geometrically with the height of the tree. We also present a direct proof of the known result that every separable Banach space with the uniform approximation property admits an equivalent norm with the metric approximation property.
\end{abstract}

\maketitle

\section{Introduction}

A Banach space $F$ has the \emph{approximation property} (AP) if for every nonempty compact set $A\subset F$ and every $\epsilon>0$ there exists a bounded linear operator $T:F\to F$ of finite rank such that
\[
\sup_{x\in A}\norm{Tx-x}<\epsilon.
\]
For $K\ge1$, the \emph{$K$-bounded approximation property} ($K$-BAP) requires in addition that $T$ can be chosen with $\norm T\le K$. We say that $F$ has the \emph{bounded approximation property} (BAP) if it has the $K$-BAP for some $K\ge1$. The \emph{metric approximation property} (MAP) is the $1$-BAP.

Pe{\l}czy\'nski and Rosenthal~\cite{PR} introduced the \emph{uniform approximation property} (UAP). A Banach space $F$ has the UAP if there are a constant $C\ge1$ and a function $r:\N\to\N$ such that for every $d$-dimensional subspace $U$ of $F$, $d\ge1$, there exists a bounded finite-rank operator $T:F\to F$ satisfying
\[
T|_U=\Id_U,\quad \norm T\le C,\quad \operatorname{rank}T\le r(d).
\]
Consequently,
\[
\mathrm{MAP}\implies\mathrm{BAP}\implies\mathrm{AP},
\quad \mathrm{UAP}\implies\mathrm{BAP}.
\]
To see the last implication, recall that $F$ has the $K$-BAP if and only if there is a net $(T_i)$ of finite-rank operators on $F$ such that
\[
\sup_i\norm{T_i}\le K,\quad T_i x\to x\quad(x\in F)
\]
in norm. One obtains such a net by directing the compact sets by inclusion and the errors by reverse order. Conversely, the uniform norm bound and a finite net argument imply uniform convergence on compact sets. If $F$ has the UAP, order its finite-dimensional subspaces $U$ by inclusion and choose an operator as above for each $U$, taking $T=0$ for $U=\{0\}$. The resulting net eventually fixes every vector and hence yields the $C$-BAP.

Following Sun, Wei, Xu and Zhang~\cite{SWXZ}, we define the optimal bounded approximation constant of $F$ by
\[
\beta(F):=\inf\{K\ge1:F\text{ has the }K\text{-BAP}\},\quad \inf\varnothing:=\infty.
\]
Thus $F$ has the BAP if and only if $\beta(F)<\infty$, and it has the MAP if and only if $\beta(F)=1$. Indeed, if $\beta(F)=1$, then for each nonempty compact set $A\subset F$ and $m\in\N$ we can choose a finite-rank operator $T$ on $F$ with $\norm T\le1+1/m$ and $\sup_{x\in A}\norm{Tx-x}<1/m$. The contraction $S=mT/(m+1)$ then satisfies
\[
\sup_{x\in A}\norm{Sx-x}\le\frac{1+\sup_{x\in A}\norm x}{m+1}\to0
\quad(m\to\infty).
\]

The AP, the BAP and the UAP are invariant under isomorphisms. Indeed, if $D:F\to G$ is an isomorphism, then $DTD^{-1}$ has the same rank as $T$ and fixes $DU$ whenever $T$ fixes $U$. The estimate
\[
\norm{DTD^{-1}}\le\norm D\norm{D^{-1}}\norm T
\]
involves the factor $\norm D\norm{D^{-1}}$, which may exceed one. In fact, a Banach space with the MAP may lose it under an equivalent renorming. This leads to the following question of Kim and Zheng~\cite[Question~4]{KZ}.
\begin{itemize}
\item[(Q)] Can every space with the BAP be renormed to have the MAP?
\end{itemize}

We answer (Q) in the negative even for spaces with the UAP. Our starting point is the dual space $E=F_0^*$ constructed in~\cite[Theorems~1.2 and~3.2]{SWXZ}. Over either the real or the complex field we have
\[
F_0\simeq\ell_1,\quad E\simeq\ell_\infty(\N),\quad 1<\beta(E)\le2,
\]
where $\simeq$ denotes an isomorphism of Banach spaces. We write $N\sim\norm{\cdot}$ when the two norms are equivalent.

\begin{theorem}\label{thm:main}
Fix $\K\in\{\mathbb R,\mathbb C\}$ and let $E$ be the space over $\K$ specified in Section~\ref{sec:initial}. There exists a nonseparable Banach space $(X,\norm{\cdot})$ with the UAP such that
\[
\min_{N\sim\norm{\cdot}}\beta((X,N))=\beta(X)=\beta(E)>1.
\]
\end{theorem}

In particular, $X$ has the BAP and fails the MAP in every equivalent norm. The following known result shows why a counterexample to (Q) with the UAP must be nonseparable.

\begin{theorem}\label{thm:separable}
Every separable Banach space $F$ with the UAP admits an equivalent norm $N$ such that
\[
\beta((F,N))=1.
\]
\end{theorem}

Theorem~\ref{thm:separable} follows from earlier results on the commuting BAP. Recall that a Banach space $F$ has the commuting BAP if there is a net $(T_i)$ of bounded finite-rank operators on $F$ such that
\[
\sup_i\norm{T_i}<\infty,\quad T_iT_j=T_jT_i\quad\text{for all }i,j,\quad T_ix\to x\quad(x\in F).
\]
For separable $F$ one can select a sequence from this net by approximating the first $n$ terms of a dense sequence to within $1/n$ at step $n$. The uniform norm bound ensures convergence on $F$. Casazza~\cite[\S7, after Theorem~7.5]{Casazza} observed that every separable space with the UAP has the commuting BAP. Johnson~\cite{Johnson72} showed that a space admitting such a commuting sequence can be renormed to have the MAP. For separable spaces, Casazza and Kalton~\cite[Corollary~2.5]{CK} proved the converse. In Appendix~\ref{sec:separable} we present a direct proof of Theorem~\ref{thm:separable} that does not require $F^*$ to be separable.

For nonseparable spaces the UAP need not imply the commuting BAP, as shown by the example of Figiel, Johnson and Pe{\l}czy\'nski~\cite[Theorem~5.2(i), (iv), (v)]{FJP}. Since the equivalence in~\cite[Corollary~2.5]{CK} is restricted to separable spaces, the failure of the commuting BAP alone does not settle (Q) for their example. For the general renorming question, a preprint contributed by Hamad~\cite[Theorem~1.1]{Hamad} proposes a counterexample with separable bidual.

The freedom to change the norm distinguishes (Q) from an earlier question of Casazza~\cite[Problem~7.7]{Casazza}. He asked whether the UAP implies the MAP in the given norm. For each integer $p\ge1$, OpenAI~\cite[Corollary~1.3]{OAI} constructed an equivalent norm on real $\ell_1$ for which the $p$-BAP fails. Over either scalar field, the space $E$ above fails the MAP although its predual $F_0$ has the MAP~\cite[Theorem~1.2]{SWXZ}. The renormed $\ell_1$ and the space $E$ both have the UAP by isomorphic invariance and the UAP of $\ell_1$ and $\ell_\infty(\N)$~\cite{PR}. In each case the usual norm of the corresponding sequence space restores the MAP.

The spaces $E$ and $X$ in Theorem~\ref{thm:main} have the same optimal bounded approximation constant in their original norms. On $E$ an equivalent norm reduces this constant to one. On $X$ no equivalent norm lowers it. The failure of the MAP in every equivalent norm would by itself still allow the infimum of the constants to be one. Our construction yields the common lower bound $\beta(E)>1$, attained at the original norm of $X$.

To obtain this lower bound, we arrange isometric copies of $E$ on trees of arbitrarily large finite height. Put $b=\beta(E)$. In the construction of Section~\ref{sec:trees}, the leaves correspond to unit coordinate vectors. At each nonleaf, any two copies of $E$ use only finitely many child subtrees in common. This allows us to approximate any finite set of generators with the same norm bound $K>b$ at every level. We thus obtain $\beta(X)\le b$. A description of $X^*$ shows that $X$ has the UAP.

Now let $N$ be an equivalent norm on $X$ and suppose that $(X,N)$ has the $K$-BAP. Each embedding $J_a:E\to X$ in the construction has a left inverse $Q_a:X\to E$. Composing finite-rank approximations with these two maps, we obtain
\[
b\le K\norm{Q_a:(X,N)\to E}\,\norm{J_a:E\to(X,N)}.
\]
The embeddings are fixed before $N$ is chosen. We must therefore select, from the family already present at each nonleaf, a left inverse whose norm we can estimate in terms of the values of $N$ on the child subtrees.

For this purpose, at each node $v$ we designate a nonempty set $\mathcal D_v$ of unit vectors in the original norm and put
\[
u_v:=\sup_{y\in\mathcal D_v}N(y).
\]
For a nonleaf $v$, choose at each child $vi$ a vector in $\mathcal D_{vi}$ whose $N$-norm is close to $u_{vi}$. Lemma~\ref{lem:selection} pairs finite truncations of norming functionals for these vectors. Their differences yield an estimate for a single left inverse $Q_a$ at $v$. In Section~\ref{sec:lower} we combine this estimate with the preceding inequality to obtain
\[
u_v\ge\frac{b}{K}\inf_{i<\lambda}u_{vi},
\]
where $\lambda$ is the number of children at each nonleaf. If $K<b$, iteration from the leaves to the roots makes the $u_v$ unbounded, contrary to the equivalence of the norms. We prove the selection lemma in Section~\ref{sec:selection}.

Throughout, $\K$ denotes either $\mathbb R$ or $\mathbb C$, and $\N=\{1,2,\ldots\}$. We write $B_F$ and $S_F$ for the closed unit ball and the unit sphere of $F$, respectively, and $\fin(F)$ for the space of bounded finite-rank operators on $F$.

\section{The initial space and the tree construction}\label{sec:trees}

\subsection{The initial space}\label{sec:initial}

We recall the construction of $E$ from~\cite[\S3.1]{SWXZ}. As in the proof of~\cite[Theorem~1.2]{SWXZ}, choose a finitely generated group $G$ without property~A. Such a group exists by~\cite[Main Theorem]{Osajda}, since for finitely generated groups non-exactness is equivalent to failure of property~A~\cite[Introduction, first paragraph]{Osajda}. Choose a finite symmetric generating set $S$ with $1_G\notin S$. By~\cite[Proposition~2.6]{SWXZ}, the constant $\kappa_S(G)$ defined in~\cite[(2.7)]{SWXZ} is positive.

Write $I_0$ and $Q_G$ for the index set and operator denoted by $I$ and $Q$ in~\cite[\S3.1, (3.1)]{SWXZ}. The set $I_0$ is countably infinite and
\[
Q_G:\ell_1(I_0)\to Z_0:=\ell_1(G)\oplus_1\ell_1(G).
\]
Taking $a=1$ in that construction, define
\[
\norm{x}_0=\norm{x}_1+\norm{Q_Gx}_{Z_0},\quad
F_0=(\ell_1(I_0),\norm{\cdot}_0),\quad E=F_0^*=E_{G,1}.
\]
Each column of $Q_G$ has norm one, so $\norm{x}_1\le\norm{x}_0\le2\norm{x}_1$. In particular, $F_0$ is separable. Taking the adjoint of the identity from $\ell_1(I_0)$ onto $F_0$ and enumerating $I_0$, we obtain an isomorphism $D:E\to\ell_\infty(\N)$ satisfying
\[
\frac{1}{2}\norm{De}_\infty\le\norm e\le\norm{De}_\infty
\quad(e\in E).
\]
Taking $a=1$ in~\cite[Theorem~3.2, (3.4)]{SWXZ}, we obtain over either scalar field
\[
1+\frac{\kappa_S(G)}{40}\le b:=\beta(E)\le2.
\]

Since $F_0$ is separable, we can choose a sequence $(u_n)$ in $B_{F_0}$ with every tail dense in $B_{F_0}$. For example, enumerate a countable dense subset and repeat each element infinitely often. Define $f_n\in B_{E^*}$ by
\[
f_n(e):=e(u_n)\quad(e\in E).
\]
By density, for every $k\ge1$ we have
\[
\sup_{n\ge k}|f_n(e)|=\sup_{u\in B_{F_0}}|e(u)|=\norm e.
\]
Hence
\begin{equation}\label{eq:norming}
\limsup_{n\to\infty}|f_n(e)|=\norm{e}\quad(e\in E).
\end{equation}
We shall use only the following three properties of $E$.
\begin{enumerate}[(i)]
\item There is an isomorphism $D:E\to\ell_\infty(\N)$ with $\norm D\le2$ and $\norm{D^{-1}}\le1$.
\item There is a sequence $(f_n)$ in $B_{E^*}$ satisfying \eqref{eq:norming}.
\item The optimal bounded approximation constant $b$ of $E$ is strictly greater than one.
\end{enumerate}

We shall use the sampling argument from the proof of~\cite[Proposition~3.1]{SWXZ} to verify the MAP for $\ell_\infty(I)$ and later to prove the UAP. Let $I$ be a nonempty set, $x_1,\ldots,x_s\in\ell_\infty(I)$ and $\delta>0$. The set of tuples $(x_1(i),\ldots,x_s(i))$, $i\in I$, is totally bounded in $\K^s$. We can therefore partition $I$ into finitely many nonempty sets on each of which every $x_j$ has oscillation at most $\delta$. Choose $i_A\in A$ for each part $A$ and put
\begin{equation}\label{eq:sampling}
(Px)(i)=x(i_A)\quad(i\in A,\ x\in\ell_\infty(I)).
\end{equation}
Then $P$ is a finite-rank contraction with $\norm{Px_j-x_j}_\infty\le\delta$ for all $j$. As the finite sets of test vectors increase and $\delta$ decreases to zero, these operators approximate the identity pointwise. Thus $\ell_\infty(I)$ has the MAP. In particular, $E$ has the MAP in the norm $e\mapsto\norm{De}_\infty$.

The following estimate applies to any Banach space $(X,N)$. Suppose that a net $(T_i)$ witnesses the $K$-BAP of $(X,N)$ and that $J:E\to(X,N)$ and $Q:(X,N)\to E$ are bounded linear operators with $QJ=\Id_E$. Each $QT_iJ$ has finite rank and
\[
\norm{QT_iJ}\le K\norm Q\norm J,\quad
\norm{QT_iJe-e}\le\norm Q\, N(T_iJe-Je)\to0.
\]
Consequently,
\begin{equation}\label{eq:transfer}
b\le K\norm{Q:(X,N)\to E}\,\norm{J:E\to(X,N)}.
\end{equation}
In Section~\ref{sec:lower}, an upper bound for $\norm Q$ will thus yield a lower bound for $\norm J$.

\subsection{The trees and their quotient maps}

We first work with any family of embeddings satisfying the finite intersection condition below. The results will then apply at every stage of the construction in Section~\ref{sec:selection}.

Fix an infinite cardinal $\lambda$, identified with its initial ordinal. For $m\ge1$, let $\lambda^{\le m}$ consist of all sequences of length at most $m$ with entries in $\lambda$, including the empty sequence. Define
\[
\mathcal T_m:=\{(m,s):s\in\lambda^{\le m}\},\quad \operatorname{ht}(m,s):=m-|s|.
\]
The root is $o_m:=(m,\varnothing)$. For a nonleaf $v=(m,s)$ and $i<\lambda$, let $vi$ denote the child obtained by appending $i$ to $s$. Let $L$ be the set of all leaves and $L_v$ the set of leaves in the subtree rooted at $v$. In particular, $L_v=\{v\}$ if $v$ is a leaf. We extend vectors on $L_v$ by zero to $L$.

We define a set $\mathcal D_v$ of designated unit vectors at each node $v$ by induction on its height. At a leaf $l$ put $\mathcal D_l:=\{\delta_l\}$, where $\delta_l=\mathbf 1_{\{l\}}$. At a nonleaf $v$ we use a family of embeddings $J_a:E\to\ell_\infty(L_v)$ indexed by a set $\mathcal A_v$ of labels. The sets $\mathcal A_v$ are pairwise disjoint and disjoint from $L$. For each $a\in\mathcal A_v$ choose indices $i_n^+,i_n^-$, $n\ge1$, all distinct, and a vector $y_i\in\mathcal D_{vi}$ for each
\[
i\in A_a:=\{i_n^+,i_n^-:n\ge1\}.
\]
Both the indices and the vectors $y_i$ may depend on $a$. We require
\[
|A_a\cap A_p|<\infty\quad(a,p\in\mathcal A_v,\ a\ne p).
\]
For $e\in E$ define
\begin{equation}\label{eq:embedding}
(J_a e)|_{L_{vi}}:=
\begin{cases}
f_n(e)y_i & i=i_n^+,\\
-f_n(e)y_i & i=i_n^-,\\
0 & i\notin A_a.
\end{cases}
\end{equation}
By \eqref{eq:norming},
\[
\norm{J_a e}_\infty=\sup_n|f_n(e)|=\norm e.
\]
We now put
\[
\mathcal D_v:=\bigcup_{a\in\mathcal A_v} J_a(S_E).
\]
At intermediate stages we allow $\mathcal A_v=\varnothing$, in which case $\mathcal D_v=\varnothing$. We call the members of all the sets $\mathcal D_v$ the \emph{generators}.

To see the role of the signs in \eqref{eq:embedding}, suppose that $v$ has height one. Then $y_i=\delta_{vi}$. Write $\delta_l^*$ for evaluation at a leaf $l$. For $h\in\ell_\infty(L_v)^*$ and scalars $t_\pm$, put $g_\pm=h+t_\pm\delta_{vi_n^\pm}^*$. Then
\[
\frac{g_+-g_-}{2}(J_a e)=\frac{t_++t_-}{2}f_n(e).
\]
The common term $h$ cancels, and the opposite signs at the two leaves make the coefficients add. We shall use this calculation at every height in the proof of Lemma~\ref{lem:selection}.

Let $X_v$ be the closed linear span in $\ell_\infty(L_v)$ of the generators at $v$ and its descendants. For any family $(Z_i)_{i\in I}$ of Banach spaces we use the supremum norm on
\[
\Big(\bigoplus_{i\in I}Z_i\Big)_{c_0}
:=\Big\{(z_i)\in\prod_{i\in I}Z_i:|\{i:\norm{z_i}\ge t\}|<\infty\text{ for all }t>0\Big\}.
\]
If $Z_i=E$ for all $i$, we denote this space by $c_0(I,E)$. For the forest and for each nonleaf $v$, respectively, let
\[
X:=\Big(\bigoplus_{m\ge1}X_{o_m}\Big)_{c_0},\quad
Y_v:=\Big(\bigoplus_{i<\lambda}X_{vi}\Big)_{c_0}\subset X_v.
\]
Indeed, the finite truncations of each element of $Y_v$ lie in $X_v$ and converge in norm. The inclusion is isometric, so $Y_v$ is closed. We identify all subtree spaces with their zero extensions in $X\subset\ell_\infty(L)$, and we write $\norm{\cdot}$ for the original supremum norm. By truncation over the roots, the generators span a dense subspace of $X$.

For each node $v$, restriction defines a contraction
\[
R_v:X\to X_v,\quad R_vx:=x|_{L_v}.
\]
Indeed, if a generator is designated at a strict ancestor of $v$, repeated application of \eqref{eq:embedding} shows that its restriction is zero or a scalar multiple of a designated vector at $v$. Every other generator restricts to itself or to zero.

The next lemma identifies the copies of $E$ in the quotient at $v$ and provides a left inverse for each embedding.

\begin{lemma}\label{lem:quotient}
For each nonleaf $v$, the map $\sum_{a}J_a e_a+Y_v\mapsto(e_a)_a$ defined on finite sums extends to an isometric isomorphism
\begin{equation}\label{eq:quotient}
X_v/Y_v\cong_{\mathrm{iso}} c_0(\mathcal A_v,E).
\end{equation}
For $a\in\mathcal A_v$, let $Q_a x$ denote the $a$-coordinate of $R_vx+Y_v$ under this isomorphism. Then $Q_a:X\to E$ satisfies
\begin{equation}\label{eq:coordinates}
Q_aJ_p=\mathbf 1_{\{a=p\}}\Id_E\quad(p\in\mathcal A_v),\quad \norm{Q_a}=1.
\end{equation}
\end{lemma}

\begin{proof}
Fix a nonleaf $v$. For $x\in X_v$ we have
\[
\operatorname{dist}(x,Y_v)=\inf_{H\subset\lambda\ \mathrm{finite}}\sup_{i\notin H}\norm{R_{vi}x}.
\]
For the upper bound, subtract the zero extensions of $R_{vi}x$ for $i\in H$. Conversely, given $y\in Y_v$ and $t>0$, choose a finite $H$ such that for all $i\notin H$,
\[
\norm{R_{vi}x}\le\norm{x-y}+\norm{R_{vi}y}\le\norm{x-y}+t.
\]
Taking the infimum over $y$ and letting $t\to0$ proves the distance formula.

If $\mathcal A_v=\varnothing$, all the generators of $X_v$ belong to $Y_v$, so $X_v=Y_v$ and the quotient is zero. Otherwise let $x=\sum_{a\in B}J_a e_a$ for a nonempty finite $B\subset\mathcal A_v$. The union of $A_a\cap A_p$ over distinct $a,p\in B$ is finite. Outside this union at most one summand contributes on any child subtree. For each $a\in B$, even after any further finite deletion the remaining components of $J_a e_a$ have supremum norm $\norm{e_a}$ by \eqref{eq:norming}. Since the finite sets containing the union are cofinal among all finite sets,
\[
\operatorname{dist}(x,Y_v)=\max_{a\in B}\norm{e_a}.
\]
Thus the map $(e_a)\mapsto\sum_a J_a e_a+Y_v$ on finitely supported families extends to an isometry from $c_0(\mathcal A_v,E)$ into $X_v/Y_v$. Its range is closed by completeness. It is also dense, since it contains the images of all the generators of $X_v$. The inverse is the map in \eqref{eq:quotient}. Under this map $J_p e+Y_v$ corresponds to the family with $e$ in coordinate $p$ and zero elsewhere. This proves the first identity in \eqref{eq:coordinates}. Since $Q_a$ is a contraction and $Q_aJ_a=\Id_E$, its norm is one.
\end{proof}

Each generator is designated at a unique node. Indeed, generators in disjoint subtrees have disjoint supports. At a nonleaf $v$, every generator designated strictly below $v$ belongs to $Y_v$, whereas $Q_a J_a e=e$ for $a\in\mathcal A_v$ and $e\in S_E$. By \eqref{eq:coordinates}, both $a$ and $e$ are uniquely determined by $J_a e$.

\subsection{The dual decomposition and the UAP}

We use $\oplus_1$ and $(\bigoplus_j Z_j)_{\ell_1}$ for direct sums with norm $\sum_j\norm{z_j}$. A sum of nonnegative numbers denotes the supremum of its finite subsums. Let
\[
\mathcal A:=\bigcup_{v\ \mathrm{nonleaf}}\mathcal A_v.
\]
Applying Lemma~\ref{lem:quotient} at successive levels, we can describe $X^*$ in terms of leaf evaluations and the maps $Q_a$. The norm identity in the next lemma will allow us to truncate functionals without increasing their norms.

\begin{lemma}\label{lem:dual}
There is an isometric isomorphism
\begin{equation}\label{eq:dual}
X^*\cong_{\mathrm{iso}}\ell_1(L)\oplus_1\Big(\bigoplus_{a\in\mathcal A}E^*\Big)_{\ell_1}.
\end{equation}
More precisely, each $g\in X^*$ has a unique representation with coefficients $g_l\in\K$ and $g_a\in E^*$ such that
\begin{align*}
g(x)=&\sum_{l\in L}g_l x(l)+\sum_{a\in\mathcal A}g_a(Q_a x),\\
\norm g=&\sum_l|g_l|+\sum_a\norm{g_a}.
\end{align*}
\end{lemma}

\begin{proof}
Fix a nonleaf $v$. For $g\in X_v^*$ put $g_i=g|_{X_{vi}}$. If $H\subset\lambda$ is finite, choose $z_i\in B_{X_{vi}}$ for $i\in H$ so that $\operatorname{Re}g_i(z_i)$ is arbitrarily close to $\norm{g_i}$, adjusting phases if necessary. The vectors have disjoint supports, so $\norm{\sum_{i\in H}z_i}\le1$. Hence
\[
\sum_i\norm{g_i}:=\sup_{H\ \mathrm{finite}}\sum_{i\in H}\norm{g_i}\le\norm g.
\]
Let
\[
\widetilde g(x):=\sum_i g_i(R_{vi}x),\quad h:=g-\widetilde g.
\]
The series converges absolutely. The functional $h$ vanishes on each child space and hence on $Y_v$ by density. It therefore induces a functional of the same norm on $X_v/Y_v$.

To see that the norms add, fix $t>0$. Choose $x\in B_{X_v}$ and a finite set $H$ such that
\[
\operatorname{Re}h(x)>\norm h-t,\quad \sum_{i\notin H}\norm{g_i}<t.
\]
Choose the $z_i$ for $i\in H$ so that $\sum_{i\in H}\operatorname{Re}g_i(z_i)>\sum_{i\in H}\norm{g_i}-t$. Replace the components of $x$ indexed by $H$ and put
\[
w:=x+\sum_{i\in H}(z_i-R_{vi}x).
\]
Then $w\in B_{X_v}$ because the norm is the supremum of the component norms, and $h(w)=h(x)$ because $w-x\in Y_v$. Consequently,
\begin{align*}
\norm g\ge&\operatorname{Re}g(w)\\
\ge&\operatorname{Re}h(x)+\sum_{i\in H}\operatorname{Re}g_i(z_i)
-\sum_{i\notin H}\norm{g_i}\\
>&\norm h+\sum_i\norm{g_i}-4t.
\end{align*}
Here the tail $\sum_{i\notin H}\norm{g_i}$ occurs twice, once in estimating $g(w)$ and once in passing from the finite sum to the full sum. Letting $t\to0$ and using the triangle inequality for the reverse estimate, we obtain
\[
\norm g=\norm h+\sum_i\norm{g_i}.
\]
Conversely, any summable family $(g_i)$ and any functional on $X_v/Y_v$ determine a functional $g=\widetilde g+h$. Restricting $g$ to the child spaces recovers the $g_i$, and subtraction then recovers $h$.

The same finite-set argument identifies the dual of a $c_0$-sum with the $\ell_1$-sum of the duals. Indeed, the restrictions of a functional to the summands have summable norms, and finite truncations determine the functional by density. Applying this fact to \eqref{eq:quotient}, we obtain
\[
h(x)=\sum_{a\in\mathcal A_v} g_a(Q_a x),\quad
\norm h=\sum_{a\in\mathcal A_v}\norm{g_a}.
\]
Iterating this decomposition down each tree of finite height, we arrive at scalar evaluations at the leaves. Successive restrictions agree with direct restriction to the smaller subtree, so the quotient terms act through the maps $Q_a$ of Lemma~\ref{lem:quotient}. Taking the $\ell_1$-sum over the roots proves \eqref{eq:dual}. In particular, the converse at each step shows that every absolutely summable family of coefficients defines a functional of the stated norm.
\end{proof}

For $g\in X^*$ define
\[
\supp g:=\{l\in L:g_l\ne0\}\cup\{a\in\mathcal A:g_a\ne0\}.
\]
Each nonzero $g_a\in E^*$ counts as one coordinate. Absolute summability implies that $\supp g$ is countable and that $g$ is the norm limit of its finite coordinate truncations. We refer to a finite family of coefficients, extended by zero on the remaining coordinates, as a \emph{row}.

To prove the UAP independently of the heights of the trees, we use the duality theorem for the UAP~\cite{Heinrich}, stated in~\cite[Theorem~7.4]{Casazza} and recalled in~\cite[proof of Theorem~2.1(b)]{FJP}. For each Banach space $F$,
\begin{equation}\label{eq:uap-duality}
F\text{ has the UAP}\quad\Longleftrightarrow\quad F^*\text{ has the UAP}.
\end{equation}
By Lemma~\ref{lem:dual} and the isomorphism $D:E\to\ell_\infty(\N)$,
\[
X^*\simeq Z:=\Big(\bigoplus_{j\in L\sqcup\mathcal A}\ell_\infty(I_j)^*\Big)_{\ell_1},\quad
I_j:=\begin{cases}\{0\}& j\in L,\\ \N&j\in\mathcal A.\end{cases}
\]
The map from $X^*$ to $Z$ is the identity on leaf coordinates and $(D^{-1})^*$ on each copy of $E^*$. It has norm at most one and its inverse has norm at most two.

Let $I=\bigsqcup_j I_j$, identifying each $I_j$ with its disjoint copy in $I$. Let $\iota_j$ be extension by zero from $I_j$ to $I$. For $g\in Z$, $x\in\ell_\infty(I)$ and $\phi\in\ell_\infty(I)^*$, define
\[
(Ag)(x):=\sum_jg_j(x|_{I_j}),\quad B\phi:=(\phi\circ\iota_j)_j.
\]
The map $A:Z\to\ell_\infty(I)^*$ is a contraction. Testing $\phi$ on finitely many disjoint blocks as in Lemma~\ref{lem:dual}, we obtain $\sum_j\norm{\phi\circ\iota_j}\le\norm\phi$. Thus $B:\ell_\infty(I)^*\to Z$ is a contraction as well. Since $\iota_j$ extends by zero off $I_j$, we have $(BAg)_j=g_j$ for every $j$.

We verify the UAP for $\ell_\infty(I)$ with a rank bound depending only on the dimension of the subspace. Let $U\subset\ell_\infty(I)$ have dimension $d\ge1$. Choose an Auerbach basis $(u_j)_{j=1}^d$ of $U$ and extend its coordinate functionals by Hahn--Banach to $\phi_j\in\ell_\infty(I)^*$, so that
\[
\norm{u_j}=\norm{\phi_j}=1,\quad \phi_j(u_k)=\delta_{jk}\quad(1\le j,k\le d).
\]
Such a basis can be obtained by maximizing the absolute determinant of $d$ vectors in $B_U$ in fixed coordinates. Replacing one column by any vector in $B_U$ shows that the corresponding coordinate functional has norm at most one.

Partition the closed unit polydisc in $\K^d$ into $p(d)$ sets of diameter at most $1/(2d)$ in the supremum norm. Group indices $i$ according to the part containing $(u_1(i),\ldots,u_d(i))$. The sampling operator $P$ in \eqref{eq:sampling} for the nonempty groups has rank at most $p(d)$ and satisfies $\norm{u_j-Pu_j}\le 1/(2d)$. Put
\[
T:=P+\sum_{j=1}^d\phi_j(\cdot)(u_j-Pu_j).
\]
Then $\operatorname{rank}T\le p(d)+d$ and
\[
Tu_k=u_k\quad(1\le k\le d),\quad
\norm T\le 1+\sum_{j=1}^d\norm{\phi_j}\norm{u_j-Pu_j}\le\frac{3}{2}.
\]
This proves the UAP for $\ell_\infty(I)$, and hence for $\ell_\infty(I)^*$ by \eqref{eq:uap-duality}.

Since $A$ and $B$ are contractions with $BA=\Id_Z$, the map $A$ is an isometry. If $U$ is a finite-dimensional subspace of $Z$ and $T$ is a finite-rank operator on $\ell_\infty(I)^*$ fixing $AU$, then $BTA$ fixes $U$ and
\[
\norm{BTA}\le\norm T,\quad \operatorname{rank}(BTA)\le\operatorname{rank}T.
\]
It follows that $Z$ has the UAP. Since $X^*\simeq Z$, another application of \eqref{eq:uap-duality} proves that $X$ has the UAP.

Finally, if $\lambda$ is uncountable, the leaf vectors form an uncountable $1$-separated subset of $X$. Thus $X$ is nonseparable.

\subsection{The approximation constant in the original norm}

To compute the optimal constant in the original norm, we use the finite intersections of the sets $A_a$. They allow us to approximate finitely many generators without increasing the norm bound at each step of the induction.

\begin{proposition}\label{prop:original}
For every family of embeddings as in this section, the space $X$ in its original norm satisfies
\[
\beta(X)\le b=\beta(E).
\]
If $\mathcal A\ne\varnothing$, then $\beta(X)=b$.
\end{proposition}

\begin{proof}
Fix $K>b$. By the definition of $b$, the space $E$ has the $K$-BAP. First consider a $c_0$-sum $Z$ of spaces $Z_i$, $i\in I$, each with the $K$-BAP. Given a finite set $A\subset Z$ and $\delta>0$, choose a finite set $H\subset I$ such that $\norm{z_i}<\delta/2$ for $z\in A$ and $i\notin H$. For $i\in H$ choose $T_i\in\fin(Z_i)$ of norm at most $K$ with $\norm{T_i z_i-z_i}<\delta/2$ for every $z\in A$. Define $T$ by
\[
(Tz)_i:=
\begin{cases}
T_i z_i & i\in H,\\
0 & i\notin H.
\end{cases}
\]
Then $T$ has finite rank, $\norm T\le K$ and $\norm{Tz-z}\le\delta/2<\delta$ for $z\in A$. Thus $Z$ has the $K$-BAP. This includes finite sums with the maximum norm.

We prove by induction on the height of $v$ that $X_v$ has the $K$-BAP. At a leaf this is immediate. Suppose that $v$ is a nonleaf and each $X_{vi}$ has the $K$-BAP. Fix a finite set $\mathcal G$ of generators at or below $v$. Let $B$ consist of the labels $a\in\mathcal A_v$ for which $J_a e\in\mathcal G$ for some $e\in S_E$. For each $z\in\mathcal G$ designated strictly below $v$, let $i(z)$ be the index of the child whose subtree contains the node of $z$. Put
\[
H:=\{i(z):z\in\mathcal G\setminus\mathcal D_v\}
\cup\bigcup_{\substack{a,p\in B\\a\ne p}}(A_a\cap A_p).
\]
The set $H$ is finite by the finite intersection condition.

Using zero extension as before, let
\[
P_Hx:=\sum_{i\in H}R_{vi}x\quad(x\in X_v).
\]
Both $P_H$ and $\Id_{X_v}-P_H$ are coordinate projections of norm at most one on $X_v$, and $P_HX_v\subset Y_v$. Consider the finite sum
\[
W:=\Big(\bigoplus_{i\in H}X_{vi}\Big)_{\ell_\infty}
\oplus_\infty \Big(\bigoplus_{a\in B}E\Big)_{\ell_\infty},
\]
where each sum carries the maximum norm and an empty sum denotes the zero space. Define $U:X_v\to W$ and $V:W\to X_v$ by
\begin{align*}
Ux=&\big((R_{vi}x)_{i\in H},(Q_a x)_{a\in B}\big),\\
V\big((z_i),(e_a)\big)=&\sum_{i\in H}z_i+
(\Id_{X_v}-P_H)\sum_{a\in B}J_a e_a.
\end{align*}
The restrictions and the maps $Q_a$ are contractions, so $\norm U\le1$. On a child subtree indexed by $i\in H$, the output of $V$ is $z_i$. On any other child subtree at most one of the terms $J_a e_a$ can be nonzero, by the choice of $H$. Since each $J_a$ is isometric, $\norm V\le1$ as well.

We claim that $VU$ fixes $\mathcal G$ pointwise. If $z\in\mathcal G$ is designated strictly below $v$, then $P_Hz=z$ and $z\in Y_v$, so every $Q_a$ with $a\in B$ vanishes on $z$. Hence $VUz=z$. If $J_a e\in\mathcal G$ is designated at $v$, then \eqref{eq:coordinates} yields
\[
VUJ_a e=P_HJ_a e+(\Id_{X_v}-P_H)J_a e=J_a e.
\]

By induction and the observation about finite sums, $W$ has the $K$-BAP. For $\delta>0$ choose $S\in\fin(W)$ such that $\norm S\le K$ and $\norm{SUz-Uz}<\delta$ for $z\in\mathcal G$. Then $T:=VSU$ has finite rank, $\norm T\le K$ and
\[
\norm{Tz-z}=\norm{V(SUz-Uz)}\le\norm{SUz-Uz}<\delta\quad(z\in\mathcal G).
\]
Direct the pairs $(\mathcal G,\delta)$ by inclusion in the first variable and reverse order in the second. By linearity, the resulting net converges pointwise to the identity on the span of the vectors designated at $v$ and its descendants. For $x\in X_v$ and $z$ in this span,
\[
\norm{Tx-x}\le(K+1)\norm{x-z}+\norm{Tz-z}.
\]
Density now implies convergence on $X_v$, completing the induction.

Taking the $c_0$-sum over the roots, we obtain the $K$-BAP for $X$. Since $K>b$ was arbitrary, $\beta(X)\le b$. If $a\in\mathcal A$, both $Q_a$ and $J_a$ have norm one in the original norms. By \eqref{eq:transfer}, every BAP constant of $X$ is at least $b$.
\end{proof}

\section{A lower bound for all equivalent norms}\label{sec:lower}

\subsection{Selection of the embeddings}

The order of the choices is essential. We first fix $X$ together with the embeddings $J_a$. We then prescribe a vector and a finitely supported functional for each child of a nonleaf $v$. The label $a$ at $v$ may depend on these data. The same $a$ must work for every $x\in X$, and convergence is pointwise in $x$. We prove the following lemma in Section~\ref{sec:selection}.

\begin{lemma}\label{lem:selection}
Let $E$ and $(f_n)$ be as in Section~\ref{sec:initial}. There exist an uncountable cardinal $\lambda$ and a family of embeddings as in Section~\ref{sec:trees} such that $\mathcal D_v\ne\varnothing$ at every node $v$ and the following assertion holds.

Let $v$ be any nonleaf. For each $i<\lambda$ choose $y_i\in\mathcal D_{vi}$ and $g_i\in X^*$ such that
\[
|\supp g_i|<\infty\quad(i<\lambda),\quad \sup_{i<\lambda}\norm{g_i}<\infty.
\]
Then there exists a label $a\in\mathcal A_v$ with the following properties. The embedding $J_a$ uses the prescribed vectors $y_i$ for all $i\in A_a$ in \eqref{eq:embedding}. For the pairs of indices defining $J_a$, put
\begin{equation}\label{eq:row-pair}
r_n:=\frac{g_{i_n^+}-g_{i_n^-}}{2},\quad
c_n:=\frac{g_{i_n^+}(y_{i_n^+})+g_{i_n^-}(y_{i_n^-})}{2}.
\end{equation}
Then
\begin{equation}\label{eq:selection}
r_n(x)-c_n f_n(Q_a x)\to0\quad(x\in X).
\end{equation}
\end{lemma}

In short, the quantifiers in \eqref{eq:selection} occur in the order
\[
\exists\, (X,(J_a)_a)\quad
\forall\, v,\ (y_i,g_i)_{i<\lambda}\ \text{as above}\quad
\exists\, a\in\mathcal A_v\quad
\forall\, x\in X.
\]
For the pairs chosen in Section~\ref{sec:selection}, the support of each $g_i$ with $i\in A_a$ misses every other selected child subtree. The rows also have zero coefficient at $a$. Thus the signs in \eqref{eq:embedding} yield $r_n(J_a e)=c_n f_n(e)$ for every $n$. The main point of the lemma is the extension of this identity, in the limit, to all of $X$.

\subsection{Growth of the lower bound along a tree}

We now apply the selection lemma to finite truncations of norming functionals. We estimate the supremum of the new norm over the designated vectors at a node in terms of the corresponding suprema at its children.

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Fix the family of embeddings in Lemma~\ref{lem:selection}. By Section~\ref{sec:trees}, the space $X$ is nonseparable and has the UAP. Since $\mathcal D_v$ is nonempty at every nonleaf, $\mathcal A\ne\varnothing$. Hence Proposition~\ref{prop:original} yields $\beta(X)=b$.

Let $N$ be any equivalent norm on $X$ and suppose that $(X,N)$ has the $K$-BAP. Multiplying $N$ by a positive scalar leaves the norms of operators on $(X,N)$ unchanged. We may therefore assume that for some $M<\infty$,
\[
\norm x\le N(x)\le M\norm x\quad(x\in X).
\]
For each node $v$ put
\[
u_v:=\sup_{y\in\mathcal D_v}N(y).
\]
Since $\varnothing\ne\mathcal D_v\subset S_X$, we have $1\le u_v\le M$.

\smallskip
\noindent\emph{One step up the tree.}
Fix a nonleaf $v$ and put $d:=\inf_{i<\lambda}u_{vi}$. We claim that $u_v\ge bd/K$. Let $0<\epsilon<1/2$. For each $i<\lambda$ choose $y_i\in\mathcal D_{vi}$ with $N(y_i)>u_{vi}-\epsilon\ge d-\epsilon$. By Hahn--Banach there is an $h_i\in X^*$ such that
\[
h_i(y_i)=N(y_i),\quad |h_i(x)|\le N(x)\quad(x\in X).
\]
In the original dual norm we have $\norm{h_i}\le M$. By Lemma~\ref{lem:dual}, each $h_i$ has a finite coordinate truncation $g_i$ with
\[
\norm{g_i-h_i}<\epsilon,\quad \norm{g_i}\le\norm{h_i}\le M.
\]
Since $\norm{y_i}=1$ and $\norm x\le N(x)$, it follows that
\[
\operatorname{Re}g_i(y_i)>d-2\epsilon,\quad
|g_i(x)|\le N(x)+\epsilon\norm x\le(1+\epsilon)N(x).
\]

Apply Lemma~\ref{lem:selection} to $(y_i,g_i)_{i<\lambda}$ and fix the resulting label $a$. By \eqref{eq:row-pair},
\[
|c_n|\ge\operatorname{Re}c_n>d-2\epsilon,\quad
|r_n(x)|\le(1+\epsilon)N(x).
\]
For each fixed $x\in X$, it follows from \eqref{eq:norming} and \eqref{eq:selection} that
\begin{align*}
(d-2\epsilon)\norm{Q_a x}
\le&\limsup_n |c_n f_n(Q_a x)|\\
=&\limsup_n |r_n(x)|\le(1+\epsilon)N(x).
\end{align*}
The equality follows from the reverse triangle inequality and requires no convergence of $(c_n)$. Since $d\ge1$ and the same $a$ works for every $x$, we have
\[
\norm{Q_a:(X,N)\to E}\le\frac{1+\epsilon}{d-2\epsilon}.
\]
Now $Q_aJ_a=\Id_E$ by Lemma~\ref{lem:quotient}, and $J_a(S_E)\subset\mathcal D_v$. By \eqref{eq:transfer},
\[
u_v\ge\norm{J_a:E\to(X,N)}\ge\frac{b(d-2\epsilon)}{K(1+\epsilon)}.
\]
The label $a$ may depend on $\epsilon$, whereas $u_v$ and $d$ are fixed. Letting $\epsilon\to0$, we conclude that
\[
u_v\ge\frac{b}{K}\inf_{i<\lambda}u_{vi}.
\]

\smallskip
\noindent\emph{Iteration.}
At every leaf $l$ we have $u_l=N(\delta_l)\ge1$. Induction on the height now yields
\[
M\ge u_{o_m}\ge\left(\frac{b}{K}\right)^m\quad(m\ge1).
\]
Thus $K\ge bM^{-1/m}$ for every $m$. Letting $m\to\infty$, we obtain $K\ge b$. Hence $\beta((X,N))\ge b$ for every equivalent norm $N$. Since $\beta(X)=b$, it follows that
\[
\min_{N\sim\norm{\cdot}}\beta((X,N))=\beta(X)=\beta(E)>1.
\qedhere
\]
\end{proof}

\section{Proof of the selection lemma}\label{sec:selection}

We construct the embeddings by transfinite recursion. At the stage when we introduce a label $a$, we also choose the pairs in \eqref{eq:row-pair}. We denote the resulting differences and scalars by $r_n^a$ and $c_n^a$. Write $a\prec p$ if $a$ is introduced before $p$. The two assertions in \eqref{eq:two-labels} below will allow us to compare $J_aE$ and $J_pE$ in both directions.

For $a\prec p$, the first assertion implies $r_k^p(J_a e)=0$ for all sufficiently large $k$. In the other direction, $r_n^a$ and $Q_a$ may both act nontrivially on $J_pE$. The second assertion allows us to replace each $J_p e$ by a finite sum $z_0$ of scalar multiples of generators at the children of the node of $p$, with
\[
Q_a z_0=Q_a J_p e,\quad r_n^a(z_0)=r_n^a(J_p e)\quad(n\ge1).
\]
The same sum works for every $n$, and each generator in the sum lies at a smaller height. Thus, once the recursion is complete, we can prove \eqref{eq:selection} on generators by induction on height. The order $\prec$ determines which of the two assertions to use at each step. We work in ZFC and make no further assumptions on cardinal arithmetic.

\subsection{Stability of coordinates}

We first show that the functionals chosen at one stage retain their values on the space constructed up to that stage. For any family as in Section~\ref{sec:trees}, write
\[
\pi_\omega x:=
\begin{cases}
x(l)&\omega=l\in L,\\
Q_a x&\omega=a\in\mathcal A
\end{cases}
\quad(\omega\in L\sqcup\mathcal A,\ x\in X).
\]
If $\omega\in L\sqcup\mathcal A$ is a coordinate in the subtree at $u$, then, extending $R_u x$ by zero, we have
\begin{equation*}\tag{R}\label{eq:restriction}
\pi_\omega x=\pi_\omega(R_u x)\quad(x\in X).
\end{equation*}
This is immediate for a leaf. If $\omega$ is a label at a node $w$ in that subtree, then $R_wR_u x=R_w x$, so the two restrictions represent the same element of $X_w/Y_w$.

For $z\in\mathcal D_v$ we define $S(z)$ by induction on the height of $v$. With the vectors $y_i$ in \eqref{eq:embedding}, put
\[
S(\delta_l):=\{l\},\quad S(J_a e):=S_a:=\{a\}\cup\bigcup_{i\in A_a} S(y_i)
\quad(e\in S_E).
\]
Since $A_a$ is countable and each $y_i$ is designated at a child of $v$, $S_a$ is countable and lies in the subtree at $v$. It does not depend on $e$. We claim that
\begin{equation}\label{eq:permanence}
\pi_\omega z=0\quad\text{whenever }z\text{ is designated and }\omega\notin S(z).
\end{equation}
Indeed, all coordinates on subtrees disjoint from the subtree at $v$ vanish on $z$. If $w$ is a strict ancestor of $v$, then $R_wz$ is supported in one child subtree, so $R_wz\in Y_w$. This proves \eqref{eq:permanence} for $z=\delta_l$. For $z=J_a e$, the only possibly nonzero coordinate at $v$ is $a$ by \eqref{eq:coordinates}. On a child subtree the restriction is zero or a scalar multiple of $y_i$ by \eqref{eq:embedding}, so the assertion follows by induction. In the recursion we choose the $y_i$ before introducing $a$. Thus every label in $S_a\setminus\{a\}$ precedes $a$.

Suppose that we enlarge the family of embeddings, keeping all the old embeddings and their defining data fixed. Since the two spaces are closed spans of nested families in $\ell_\infty(L)$, the inclusion $X^{\mathrm{old}}\subset X^{\mathrm{new}}$ is isometric. We have
\[
\pi_\omega^{\mathrm{new}}|_{X^{\mathrm{old}}}=
\begin{cases}
\pi_\omega^{\mathrm{old}} & \omega\text{ an old coordinate},\\
0 & \omega\text{ a new label}.
\end{cases}
\]
By continuity it suffices to check this on an old generator $z$ at $v$. Leaf evaluations are unchanged, and every new label lies outside $S(z)$. Consider an old label $p$ at $w$. If $w$ is a strict ancestor of $v$ or the two subtrees are disjoint, then $Q_pz=0$ in both spaces. Otherwise $w=v$ or $w$ is a descendant of $v$. Iterating \eqref{eq:embedding} along the path from $v$ to $w$ yields $R_wz=0$ or $R_wz=tJ_u e$ for an old label $u$ at $w$. In the latter case the data $t,u,e$ are unchanged, so \eqref{eq:coordinates} yields $Q_pz=t\mathbf 1_{\{p=u\}}e$ in both spaces.

Consequently, if we extend the coefficient row of a functional $g$ by zero at all new labels, the resulting functional $\widetilde g$ satisfies
\[
\widetilde g|_{X^{\mathrm{old}}}=g,\quad \norm{\widetilde g}=\norm g,
\]
where the norm identity follows from Lemma~\ref{lem:dual}. This applies in particular to the passage from any intermediate stage to the final space.

\subsection{Cardinals and enumeration}

We shall use $\lambda$ children at each nonleaf and $\kappa$ stages in the recursion. At each stage where a label is introduced, we shall choose the $n$th pair of rows from a group of size $\tau_n$.

We identify cardinals with initial ordinals. For an infinite cardinal $\rho$ we use $\rho\cdot\rho=\rho$ and write
\[
\operatorname{cf}(\rho):=\min\{|A|:A\subset\rho,\ \sup A=\rho\}.
\]
We choose an infinite cardinal $\mu_1>|E^*|+2^{\aleph_0}$ and put
\[
\mu_{n+1}:=2^{\mu_n},\quad
\lambda:=\sup_n\mu_n,\quad \tau_n:=\mu_n^+,\quad \kappa:=2^\lambda.
\]
Here $\mu_n^+$ denotes the successor cardinal of $\mu_n$. Each $\tau_n$ is regular. Indeed, a union of fewer than $\tau_n$ sets of cardinality less than $\tau_n$ has cardinality at most $\mu_n\cdot\mu_n=\mu_n$. Since $\mu_n<\tau_n\le\mu_{n+1}<\lambda$, the $\tau_n$ increase strictly to $\lambda$ and $\operatorname{cf}(\lambda)=\aleph_0$. We shall use regularity within each group of $\tau_n$ rows.

We use two facts about $\kappa$. The first, \eqref{eq:cardinality} below, ensures that there are enough branches to meet all earlier requirements. The second, $\operatorname{cf}(\kappa)>\lambda$, ensures that all the labels in any prescribed family of data are available together at some stage. We prove this second fact after describing the enumeration.

To count the branches $s=(s_n)$ with $s_n<\tau_n$ and the possible data sets, we use the identities
\begin{equation}\label{eq:cardinality}
\kappa=\lambda^{\aleph_0}=\prod_{n\ge1}\tau_n,\quad \kappa^\lambda=\kappa.
\end{equation}
To prove these identities, observe that $\lambda=\bigcup_n\mu_n$. Thus $A\mapsto(A\cap\mu_n)_n$ is injective on $\mathcal P(\lambda)$, and
\[
2^\lambda\le\prod_{n\ge1}2^{\mu_n}
=\prod_{n\ge1}\mu_{n+1}
\le\prod_{n\ge1}\tau_{n+1}
\le\prod_{n\ge1}\tau_n,
\]
where the last inequality follows by inserting a fixed first coordinate. Conversely,
\[
\prod_n\tau_n\le\lambda^{\aleph_0}
\le(2^\lambda)^\lambda=2^{\lambda\cdot\lambda}=2^\lambda.
\]
This proves both identities in \eqref{eq:cardinality}.

At each nonleaf $v$ we reserve a set $\Lambda_v$ of $\kappa$ labels. We choose these sets pairwise disjoint and disjoint from $L$, and put
\[
\Omega:=L\sqcup\bigsqcup_v\Lambda_v,\quad
\Omega_v:=L_v\sqcup\bigsqcup_{w\text{ in the subtree at }v}\Lambda_w,
\]
where the unions run over nonleaves and the subtree at $v$ includes $v$. The sets $\Omega_{vi}$ are pairwise disjoint for $i<\lambda$, even before we decide which labels to use. Since the forest has $\lambda$ nodes, $|\Omega|=\kappa$. At each nonleaf $v$ we consider formal data of the form
\[
\big(v,(y_i,g_i)_{i<\lambda}\big),\quad
y_i=\begin{cases}
\delta_{vi}&vi\text{ a leaf},\\
(p,e)\in\Lambda_{vi}\times S_E&vi\text{ a nonleaf}.
\end{cases}
\]
Each row $g_i$ has finite support in $\Omega$, with scalar coefficients at leaves and coefficients in $E^*$ at labels. A row uses a label precisely when its coefficient there is nonzero. We allow zero rows and require
\[
\sup_{i<\lambda}\sum_{\omega\in\Omega}\norm{(g_i)_\omega}<\infty.
\]
Once all labels used by the rows are available, Lemma~\ref{lem:dual} identifies this condition with $\sup_i\norm{g_i}<\infty$. Since $E\simeq\ell_\infty(\N)$, we have $|E|=2^{\aleph_0}$, so there are at most $\kappa$ choices for each $y_i$. There are also at most $\kappa$ choices for each $g_i$, since $|\Omega|=\kappa$, $|E^*|<\lambda$ and the support is finite. By \eqref{eq:cardinality}, the total number of data sets in the forest is at most $\lambda\cdot\kappa^\lambda=\kappa$.

Since $\kappa\cdot\kappa=\kappa$, we can arrange the data in $\kappa$ stages so that each data set occurs $\kappa$ times. For $\alpha\le\kappa$ let $\Gamma_\alpha$ consist of $L$ and all labels introduced at stages $\xi<\alpha$. Let $X_\alpha$ be the space of Section~\ref{sec:trees} formed from the corresponding embeddings. Initially $\Gamma_0=L$. At a nonzero limit stage $\eta$ we have
\[
\Gamma_\eta=\bigcup_{\alpha<\eta}\Gamma_\alpha,\quad
X_\eta=\overline{\bigcup_{\alpha<\eta}X_\alpha}^{\,\ell_\infty(L)}.
\]
Indeed, every generator present at $\eta$ occurs at some earlier stage. The finite intersection condition persists, since any two labels present at $\eta$ already occur together at an earlier stage.

At stage $\alpha<\kappa$ the coordinate maps are defined precisely for $\omega\in\Gamma_\alpha$. We skip the current occurrence if a vector or a row uses a label outside $\Gamma_\alpha$. Otherwise we interpret each $(p,e)$ as $J_pe$ and each row as a functional on $X_\alpha$. We then introduce one embedding at $v$ by the construction below. Its label cannot occur in any of the current rows.

We verify that every choice of data in Lemma~\ref{lem:selection} for $X_\kappa$ occurs after all its labels are available. We use $\operatorname{cf}(\kappa)>\lambda$ (see \cite[Corollary~5.12]{Jech}). For completeness, suppose that $(\alpha_i)_{i<\lambda}$ is cofinal in $\kappa$. Under a bijection from $\kappa$ onto $\mathcal P(\lambda)$ the initial segments $\alpha_i$ have images $\mathcal C_i$ satisfying
\[
\mathcal P(\lambda)=\bigcup_{i<\lambda}\mathcal C_i,\quad
|\mathcal C_i|<2^\lambda.
\]
Since $\lambda\cdot\lambda=\lambda$, we can partition $\lambda$ into sets $H_i$ of size $\lambda$, $i<\lambda$. For each $i$ we have $|\mathcal C_i|<|\mathcal P(H_i)|$. Choose $B_i\subset H_i$ distinct from every $A\cap H_i$ with $A\in\mathcal C_i$. Then $B=\bigcup_{i<\lambda}B_i$ satisfies $B\cap H_i=B_i$ for all $i$, so $B$ belongs to none of the $\mathcal C_i$, a contradiction.

Now let $U$ be the set of labels used by a given choice of final data. Each of the $\lambda$ vectors uses at most one label in its formal description, and each row has finite support. Hence $|U|\le\lambda$. If $\xi(p)$ denotes the stage at which $p$ was introduced, then
\[
\alpha_0:=\sup_{p\in U}\big(\xi(p)+1\big)<\kappa
\quad(\sup\varnothing=0).
\]
All required labels belong to $\Gamma_{\alpha_0}$. The $\kappa$ occurrences of the data are unbounded in $\kappa$, since every proper initial segment has cardinality less than $\kappa$. Thus some occurrence is processed at a stage $\alpha\ge\alpha_0$. By coordinate stability, its rows extended by zero to $X_\kappa$ are precisely the prescribed rows.

\subsection{Pairing the rows}

Fix a stage at which the data at $v$ are available. We need pairs of rows whose differences have disjoint supports. We also require $\supp g_i\cap\Omega_{vj}=\varnothing$ whenever $i$ and $j$ are distinct selected indices. To impose both conditions, choose distinct markers $[j]$, $j<\lambda$, outside $\Omega$ and put
\[
F_i:=\supp g_i\cup\{[i]\}\cup
\{[j]:\supp g_i\cap\Omega_{vj}\ne\varnothing\}.
\]
The marker $[i]$ identifies the row, and we include $[j]$ whenever its support meets the subtree at $vj$. Since the sets $\Omega_{vj}$ are pairwise disjoint, $|F_i|\le 2|\supp g_i|+1$.

\begin{lemma}\label{lem:pairing}
For the cardinals and sets $F_i$ above, there exist pairwise disjoint sets $I_n\subset\lambda$ of size $\tau_n$ and finite sets $R_n$ such that for all distinct $i,j\in I_n$,
\[
F_i\cap F_j=R_n,\quad g_i|_{R_n\cap\Omega}=g_j|_{R_n\cap\Omega}.
\]
For $i\in I_n$ put $P_i=F_i\setminus R_n$. The sets $P_i$ are pairwise disjoint as $i$ ranges over $\bigcup_n I_n$, and
\[
[i]\notin\bigcup_n R_n\quad\Big(i\in\bigcup_n I_n\Big).
\]
For each $n$ we can partition $I_n$ into pairs and index them bijectively by the prefixes $(s_1,\ldots,s_n)\in\prod_{j\le n}\tau_j$. For a branch $s\in\prod_n\tau_n$, denote the pair indexed by its first $n$ entries by $(i_n^+,i_n^-)$ and put
\[
P(n,s):=P_{i_n^+}\cup P_{i_n^-}.
\]
For every countable set $H$ of coordinates and auxiliary symbols,
\begin{equation}\label{eq:prefixes}
\big|\{s:P(n,s)\cap H\ne\varnothing\text{ for infinitely many }n\}\big|\le 2^{\aleph_0}.
\end{equation}
\end{lemma}

\begin{proof}
We construct the groups successively. Before choosing the $n$th group we have used at most $\sum_{j<n}\tau_j<\tau_n$ indices, since the $\tau_j$ increase strictly. Thus $\lambda$ indices remain.

We choose $\tau_n$ unused indices and apply the $\Delta$-system argument of \cite[proof of Theorem~9.18]{Jech} to the indexed sets $F_i$. Since $\tau_n$ is uncountable and regular, we may retain $\tau_n$ indices with $|F_i|=k$ for some fixed $k<\infty$. We prove by induction on $k$ that we can retain $\tau_n$ indices for which the intersection of the sets at any two distinct indices is the same set $R_n$, called the root. For $k=0$ take $R_n=\varnothing$. If a point belongs to $\tau_n$ of the sets, we keep these indices and remove the point from each set. Applying the induction hypothesis and adjoining the point to the resulting root yields the desired family.

Otherwise, writing $B$ for the current index set, we have $|\{i\in B:u\in F_i\}|<\tau_n$ for every $u$. By regularity, whenever $|H|<\tau_n$,
\[
\Big|\bigcup_{u\in H}\{i\in B:u\in F_i\}\Big|<\tau_n.
\]
After choosing $\xi<\tau_n$ pairwise disjoint sets, let $H$ be their union. Since $|H|\le k\cdot|\xi|<\tau_n$, we can choose another set disjoint from $H$. Continuing for $\tau_n$ steps yields $R_n=\varnothing$.

In either case the number of possible coefficient patterns on $R_n\cap\Omega$ is at most
\[
\big(|E^*|+2^{\aleph_0}\big)^{|R_n|}<\tau_n.
\]
By regularity we may keep $\tau_n$ indices with identical coefficients on $R_n\cap\Omega$. The sets $P_i=F_i\setminus R_n$ in this group are pairwise disjoint. Let $U$ be the union of the sets $P_j$ retained in earlier groups. Since each $P_j$ is finite,
\[
|U|\le\aleph_0\cdot\sum_{m<n}\tau_m<\tau_n.
\]
Each point of $U$ belongs to at most one current $P_i$. We can therefore discard all rows with $P_i\cap U\ne\varnothing$ and still retain $\tau_n$ rows.

A marker of a retained row may occur in the root of a later group. We therefore wait until all roots have been chosen and then discard every row $i$ with $[i]\in\bigcup_m R_m$. This removes at most countably many indices in all, since the markers are distinct and the roots finite. The remaining index sets $I_n$ still have cardinality $\tau_n$. A root may meet a set $P_i$ from another group.

Since $2\cdot\tau_n=\tau_n=\prod_{j\le n}\tau_j$, we can partition $I_n$ into pairs, order each pair and index the pairs by prefixes of length $n$. Write $s|_n=(s_1,\ldots,s_n)$. For a countable set $H$, put
\[
\mathcal C_H:=\{s|_n:s\in\textstyle\prod_j\tau_j,\ n\ge1,\
P(n,s)\cap H\ne\varnothing\}.
\]
Each point of $H$ belongs to at most one $P_i$, and each $i$ occurs in the pair for just one prefix. Hence $\mathcal C_H$ is countable. For a branch counted in \eqref{eq:prefixes}, the set $\{s|_n:n\ge1\}\cap\mathcal C_H$ contains prefixes of arbitrarily large length and thus determines every entry of $s$. We thus obtain an injection of these branches into $\mathcal P(\mathcal C_H)$, proving \eqref{eq:prefixes}.
\end{proof}

\subsection{Choosing an embedding and preserving earlier requirements}

Apply Lemma~\ref{lem:pairing} to the rows at the current stage. For $i,j\in\bigcup_n I_n$, the definition of $F_i$ and the exclusion of the selected markers from all roots imply
\begin{equation}\label{eq:markers}
[i]\in P_i,\quad
\supp g_i\cap\Omega_{vj}\ne\varnothing\ \Longrightarrow\ [j]\in P_i.
\end{equation}
Thus for distinct selected indices $i,j$, even in different groups, $\supp g_i\cap\Omega_{vj}=\varnothing$. Otherwise $[j]$ would belong to both $P_i$ and $P_j$.

For a branch $s\in\prod_n\tau_n$, form $r_n,c_n$ as in \eqref{eq:row-pair} from the pairs along $s$. The rows of the $n$th pair agree on $R_n\cap\Omega$, so their difference satisfies
\begin{equation}\label{eq:petals}
\supp r_n\subset P(n,s)\cap\Omega.
\end{equation}
In particular the supports on the left are pairwise disjoint as $n$ varies.

When a label $p$ is introduced, we record the differences $r_n^p$ and the scalars $c_n^p$ formed at that stage. We also record the countable set
\[
D_p:=\{p\}\cup\bigcup_{n\ge1}\supp r_n^p.
\]
The set $S_p$ contains all coordinates that can be nonzero on $J_pE$, whereas $D_p$ contains the coordinates needed to evaluate $Q_p$ and every $r_n^p$. Since the rows use only coordinates already available, every label in $(D_p\cup S_p)\setminus\{p\}$ precedes $p$.

At stage $\alpha$ we seek a branch $s$ such that for each earlier label $p$, the sets $P(n,s)$ are eventually disjoint from each of the sets
\begin{equation}\label{eq:avoid}
S_p,\quad \{[j]:D_p\cap\Omega_{vj}\ne\varnothing\},\quad
\{[j]:j\in A_p\}.
\end{equation}
We impose the third condition only for labels $p$ at $v$. The first condition makes $r_n$ vanish eventually on $J_pE$. The second ensures that only finitely many selected child subtrees meet $D_p$. The third ensures the finite intersection condition at $v$.

Each set in \eqref{eq:avoid} is countable. For the second set, a point of $D_p$ belongs to at most one $\Omega_{vj}$. By \eqref{eq:prefixes}, a fixed requirement excludes at most $2^{\aleph_0}$ branches. Since we add at most one label per stage, the total number of excluded branches is at most
\[
3\cdot|\alpha|\cdot 2^{\aleph_0}
\le\max\{|\alpha|,2^{\aleph_0}\}<\kappa.
\]
By \eqref{eq:cardinality} there are $\kappa$ branches, so we may choose one that satisfies all the requirements. The estimate does not require regularity of $\kappa$. The index beyond which a given set is avoided may depend on $p$ and on the set.

Choose $a\in\Lambda_v\setminus\Gamma_\alpha$, which is possible since $|\alpha|<\kappa$. Set $A_a=\{i_n^+,i_n^-:n\ge1\}$ for the chosen branch. By \eqref{eq:markers}, $[i_n^\pm]\in P(n,s)$, so the third condition implies $|A_a\cap A_p|<\infty$ for every earlier $p$ at $v$. We define $J_a$ by \eqref{eq:embedding} with the prescribed vectors and record $r_n^a=r_n$, $c_n^a=c_n$ and $D_a$. By coordinate stability, the values $g_i(y_i)$ used in $c_n^a$ remain unchanged at all later stages. This completes the recursive step.

Put $X=X_\kappa$. We apply \eqref{eq:avoid} at the stage when we introduce a label $p$ at $w$. For each $a\prec p$ we obtain
\begin{equation}\label{eq:two-labels}
\begin{split}
&\supp r_k^p\cap S_a=\varnothing \quad\text{for all sufficiently large }k,\\
&B_{a,p}:=\{j\in A_p:\Omega_{wj}\cap D_a\ne\varnothing\}
\quad\text{is finite}.
\end{split}
\end{equation}
Indeed, when choosing $p$ we applied the first condition to $S_a$, so the first assertion follows from \eqref{eq:petals}. For every $j\in B_{a,p}$ the pair containing $j$ has $[j]$ in its set $P(k,s)$. By the second condition only finitely many such pairs occur. We thus obtain one finite set $B_{a,p}$ for $Q_a$ and all the differences $r_n^a$.

We also have $\mathcal D_v\ne\varnothing$ at every node $v$. This holds at the leaves. If it holds at all children of $v$, choose $y_i\in\mathcal D_{vi}$ and set $g_i=0$ for each $i<\lambda$. By the enumeration argument we process these data at some stage and introduce an embedding at $v$. The assertion follows by induction on height.

\subsection{Verification of the limit}

\begin{proof}[Proof of Lemma~\ref{lem:selection}]
Fix a nonleaf $v$ and data $(y_i,g_i)_{i<\lambda}$ in the final space as in the lemma. By Lemma~\ref{lem:dual} the coefficient rows of the $g_i$ satisfy the condition in our enumeration. Represent $y_i=J_p e$ at each nonleaf $vi$ by $(p,e)$. We processed these data at some stage, so the resulting embedding $J_a$ uses the prescribed $y_i$ for $i\in A_a$. By coordinate stability, $r_n=r_n^a$ and $c_n=c_n^a$ are precisely the differences and scalars in \eqref{eq:row-pair}. Put
\[
\Phi_n:=r_n-c_n f_n\circ Q_a.
\]
We prove by induction on $\operatorname{ht}(w)$ that for each $z\in\mathcal D_w$ there exists $n_0(z)$ such that $\Phi_n(z)=0$ whenever $n\ge n_0(z)$.

\smallskip
\noindent\emph{Leaves.}
For a leaf $l$, $Q_a\delta_l=0$ by \eqref{eq:permanence}. The $r_n$ have pairwise disjoint supports by \eqref{eq:petals} and Lemma~\ref{lem:pairing}. Thus $r_n(\delta_l)$ can be nonzero for at most one $n$.

\smallskip
\noindent\emph{Induction step.}
Let $z=J_p e$ be designated at a node $w$ of positive height, and assume the assertion for all generators at smaller heights. We distinguish three cases according to the order in which the labels were introduced.

\smallskip
\noindent\emph{Case $p\prec a$.}
Since $a\notin S_p$, \eqref{eq:permanence} implies $Q_aJ_p e=0$. By the first part of \eqref{eq:two-labels}, with $p$ the earlier label, $\supp r_n^a\cap S_p=\varnothing$ for all sufficiently large $n$. Hence $r_n(J_p e)=0$ and thus $\Phi_n(J_p e)=0$ for all such $n$.

\smallskip
\noindent\emph{Case $p=a$.}
For $i\in A_a$ we have $a\notin\supp g_i$, since $g_i$ was available before we chose $a$. Moreover, \eqref{eq:markers} and the disjointness of the $P_i$ imply
\[
\supp g_i\cap\Omega_{vj}=\varnothing\quad(j\in A_a\setminus\{i\}).
\]
By \eqref{eq:permanence} the only coordinates that can contribute to $g_i(J_a e)$ therefore lie in $\Omega_{vi}$. By \eqref{eq:restriction} with $u=vi$, the two vectors $J_a e$ and $R_{vi}J_a e$ agree on these coordinates. All coordinates outside $\Omega_{vi}$ vanish on $R_{vi}J_a e$ by \eqref{eq:permanence}, since it is a scalar multiple of $y_i$. Thus $g_i(J_a e)=g_i(R_{vi}J_a e)$, and \eqref{eq:embedding} yields
\begin{align*}
g_{i_n^\pm}(J_a e)=&\pm f_n(e)g_{i_n^\pm}(y_{i_n^\pm}),\\
r_n(J_a e)=&c_n f_n(e)=c_n f_n(Q_aJ_a e).
\end{align*}
Thus $\Phi_n(J_a e)=0$ for every $n$.

\smallskip
\noindent\emph{Case $a\prec p$.}
We use the second assertion of \eqref{eq:two-labels} to reduce the calculation of every $\Phi_n(J_p e)$ to generators at smaller heights. For each $j\in A_p$ write $R_{wj}J_p e=t_j u_j$ with $u_j\in\mathcal D_{wj}$ as in \eqref{eq:embedding}. Set
\[
z_0:=\sum_{j\in B_{a,p}}R_{wj}J_p e
=\sum_{j\in B_{a,p}}t_j u_j\in Y_w.
\]
The set $B_{a,p}$ is finite and independent of $n$. We claim that
\begin{equation}\label{eq:finite-reduction}
\pi_\omega(J_p e-z_0)=0\quad(\omega\in D_a).
\end{equation}
Fix $\omega\in D_a$. If $\omega\in\Omega_{wj}$ for some $j$, then
\[
R_{wj}z_0=
\begin{cases}
R_{wj}J_p e & j\in B_{a,p},\\
0 & j\notin B_{a,p}.
\end{cases}
\]
In the second case $\omega\in D_a\cap\Omega_{wj}$ implies $j\notin A_p$ by the definition of $B_{a,p}$. Hence $R_{wj}J_p e=0$ there as well. In either case \eqref{eq:restriction} with $u=wj$ yields $\pi_\omega(J_p e-z_0)=\pi_\omega(R_{wj}(J_p e-z_0))=0$. If $\omega$ is a label at $w$, then $\omega\ne p$ since $p\notin D_a$. Thus $Q_\omega J_p e=0$ by \eqref{eq:coordinates}, and $Q_\omega z_0=0$ since $z_0\in Y_w$. At a strict ancestor of $w$ both vectors lie in one child space and have zero quotient coordinates. Both vanish on disjoint subtrees. This proves \eqref{eq:finite-reduction}.

When $w$ is a strict ancestor of $v$, $Q_aJ_p e$ need not vanish. This is why we included $a$ in $D_a$. Since $D_a$ also contains every $\supp r_n$, \eqref{eq:finite-reduction} yields
\[
Q_aJ_p e=Q_a z_0,\quad r_n(J_p e)=r_n(z_0)\quad(n\ge1).
\]
Consequently, for every $n$ we have
\[
\Phi_n(J_p e)=\Phi_n(z_0)=\sum_{j\in B_{a,p}}t_j\Phi_n(u_j).
\]
If $B_{a,p}$ is empty, the sum is zero. Otherwise the induction hypothesis at the children of $w$ makes the sum zero for $n\ge\max_{j\in B_{a,p}}n_0(u_j)$. This completes the induction.

\smallskip
\noindent\emph{Passage to the whole space.}
Put $M=\sup_{i<\lambda}\norm{g_i}<\infty$. By \eqref{eq:row-pair}, $\norm{r_n}\le M$ and $|c_n|\le M$. Since $\norm{f_n},\norm{Q_a}\le1$, we obtain $\norm{\Phi_n}\le 2M$. For any finite linear combination $z$ of generators, $\Phi_n(z)=0$ for all sufficiently large $n$. Hence for each $x\in X$,
\[
\limsup_n|\Phi_n(x)|=\limsup_n|\Phi_n(x-z)|\le 2M\norm{x-z}.
\]
Taking the infimum over the dense span of the generators proves \eqref{eq:selection}.
\end{proof}

\appendix
\section{A direct proof in the separable case}\label{sec:separable}

We prove Theorem~\ref{thm:separable} in two steps. We first construct a finite-rank operator that fixes prescribed vectors and whose adjoint fixes prescribed functionals, following~\cite[Lemmas~2 and~3]{Johnson71}. This step requires no separability assumption. We then use a dense sequence in $F$ to construct approximating operators whose finite products are uniformly bounded.

\subsection{Simultaneous approximation}

\begin{lemma}\label{lem:simultaneous}
Suppose that $F^*$ has the UAP with constant $C_*\ge1$. For every pair of finite-dimensional subspaces $U\subset F$ and $V\subset F^*$ there is an operator $S\in\fin(F)$ such that
\begin{equation}\label{eq:simultaneous}
\norm S\le 2C_*+1,\quad S|_U=\Id_U,\quad S^*|_V=\Id_V.
\end{equation}
\end{lemma}

\begin{proof}
We need only finite-rank operators fixing prescribed finite-dimensional subspaces of $F^*$ with a uniform norm bound. The rank estimate in the UAP will play no role. Order the finite-dimensional subspaces $W\subset F^*$ containing $V$ by inclusion. For each such $W$ choose $B_W\in\fin(F^*)$ with $\norm{B_W}\le C_*$ and $B_W|_W=\Id_W$, taking $B_0=0$ if $W=\{0\}$. Identifying $F$ with its canonical image in $F^{**}$, we have
\[
(B_W^*x)(f)=x(B_W f)=f(x)\quad(x\in F,\ f\in W).
\]
The range $H_W:=\operatorname{ran}B_W^*$ is finite-dimensional. Apply the principle of local reflexivity \cite{LR} in the form of \cite[Theorem~1.1]{JO} to $H_W\subset F^{**}$ and $W\subset F^*$. We obtain a linear map $L_W:H_W\to F$ such that
\[
\norm{L_W}\le2,\quad f(L_W z)=z(f)\quad(z\in H_W,\ f\in W).
\]
It follows that $R_W:=L_W B_W^*|_F$ satisfies
\[
R_W\in\fin(F),\quad \norm{R_W}\le2C_*,\quad f(R_W x)=f(x)\quad(f\in W,\ x\in F).
\]
Thus $R_W^*$ fixes $V$ for every $W$. For any $f\in F^*$, we also have $R_W^*f=f$ as soon as $W$ contains $V+\K f$.

If $U=\{0\}$, any $R_W$ satisfies \eqref{eq:simultaneous}. Otherwise, choose a basis $(u_j)_{j=1}^d$ of $U$ and extend its coordinate functionals to $\psi_j\in F^*$. For any $f_1,\ldots,f_d\in F^*$, once $W$ contains all the $f_j$ we have
\[
\sum_{j=1}^d f_j(R_Wu_j)=\sum_{j=1}^d f_j(u_j).
\]
Every continuous linear functional on $F^d$ with the maximum norm is of the form $(z_j)\mapsto\sum_{j=1}^d f_j(z_j)$. Hence
\[
(R_Wu_j)_{j=1}^d\to(u_j)_{j=1}^d\quad\text{weakly}.
\]
By Hahn--Banach separation, the weak and norm closures of a convex set coincide. Applying this to the convex hull of the tuples in $F^d$, we can approximate all the $u_j$ simultaneously with the same convex coefficients. Thus there is a finite convex combination $R$ of the $R_W$ such that
\[
\sum_{j=1}^d\norm{\psi_j}\norm{u_j-Ru_j}<1,\quad \norm R\le2C_*,\quad R^*|_V=\Id_V.
\]
Define
\[
Sx:=Rx+\sum_{j=1}^d\psi_j(x)(u_j-Ru_j).
\]
The operator $S$ has finite rank, fixes each $u_j$ and satisfies $\norm{S-R}<1$. Since $R^*$ fixes $V$, we have
\[
f(Sx-Rx)=\sum_{j=1}^d\psi_j(x)f(u_j-Ru_j)=0\quad(x\in F,\ f\in V).
\]
Hence $S^*$ fixes $V$ and $\norm S\le\norm R+\norm{S-R}\le2C_*+1$.
\end{proof}

\subsection{Finite products of the approximating operators}

We shall choose commuting operators whose products simplify when the indices are distinct. To handle repetitions of the least index, we average over successive blocks and adjust the denominator.

\begin{proof}[Proof of Theorem~\ref{thm:separable}]
Let $F$ be a separable Banach space with the UAP. By \eqref{eq:uap-duality}, $F^*$ has the UAP with some constant $C_*\ge1$. Let $C:=2C_*+1$ and fix a dense sequence $(x_n)$ in $F$. At step $n$ we apply Lemma~\ref{lem:simultaneous} with
\[
U:=\operatorname{span}\{x_1,\ldots,x_n\}+\sum_{i<n}\operatorname{ran}S_i,\quad
V:=\sum_{i<n}\operatorname{ran}S_i^*.
\]
Only finitely many earlier ranges occur at step $n$, so $U$ and $V$ are finite-dimensional. We need no dense sequence in $F^*$. Write $S_n$ for the operator obtained from the lemma. Then $\norm{S_n}\le C$. For $i<j$, the operator $S_j$ fixes $\operatorname{ran}S_i$ and $S_j^*$ fixes $\operatorname{ran}S_i^*$. Consequently, $S_jS_i=S_i$ and $(S_iS_j)^*=S_j^*S_i^*=S_i^*$. Thus
\begin{equation}\label{eq:products}
S_jS_i=S_iS_j=S_i\quad(i<j).
\end{equation}
For $x\in F$ and $n\ge j$, we have $S_nx_j=x_j$ and hence
\[
\norm{S_nx-x}\le(C+1)\norm{x-x_j}.
\]
By density, $S_nx\to x$ for all $x\in F$. If the least index $i$ in a product occurs $r$ times, then \eqref{eq:products} reduces the product to $S_i^r$. The operators $S_i$ need not be idempotent, so we must control these powers.

Choose an integer $h\ge C$ and let
\[
p_m:=\frac{m(m-1)}{2},\quad T_m:=\frac{1}{m+h}\sum_{j=1}^m S_{p_m+j}.
\]
The blocks are consecutive and disjoint. The extra $h$ in the denominator controls repeated factors while preserving convergence. Indeed, for $x\in F$,
\[
\norm{T_mx-x}\le\sup_{i>p_m}\norm{S_i x-x}+\frac{h}{m+h}\norm x\to0.
\]
Expand $(m+h)^kT_m^k$ for $k\ge1$. Group the terms according to the least index $p_m+j$ and its multiplicity $r$. There are $\binom{k}{r}$ choices for the positions of this index and $m-j$ choices for each remaining position. With $0^0:=1$, the group therefore has $\binom{k}{r}(m-j)^{k-r}$ terms. Each equals $S_{p_m+j}^r$ and has norm at most $h^r$. Hence
\begin{align*}
(m+h)^k\norm{T_m^k}
\le&\sum_{j=1}^m\sum_{r=1}^k\binom{k}{r}(m-j)^{k-r}h^r\\
=&\sum_{t=0}^{m-1}\big((t+h)^k-t^k\big)\\
=&\sum_{t=m}^{m+h-1}t^k-\sum_{t=0}^{h-1}t^k
\le h(m+h)^k.
\end{align*}
The first equality is the binomial theorem with $t=m-j$. For the second, both expressions reduce to
\[
\sum_{t=0}^{m+h-1}t^k-\sum_{t=0}^{h-1}t^k-\sum_{t=0}^{m-1}t^k,
\]
so the identity also holds when $m<h$. We conclude that $\norm{T_m^k}\le h$ for all $m,k\ge1$.

If $m<n$, every index in the $m$th block precedes every index in the $n$th block. Thus \eqref{eq:products} yields
\[
T_mT_n=T_nT_m=\frac{n}{n+h}T_m.
\]
Thus the $T_m$ commute. For $m_1<\cdots<m_s$ and positive integers $k_1,\ldots,k_s$ we obtain
\[
T_{m_1}^{k_1}\cdots T_{m_s}^{k_s}
=\Big(\prod_{j=2}^s\Big(\frac{m_j}{m_j+h}\Big)^{k_j}\Big)T_{m_1}^{k_1}.
\]
Let $\mathcal P$ consist of all finite products of the $T_m$, including the empty product $\Id_F$. Since the scalar factor above is at most one and $h\ge1$, we have
\[
\sup_{T\in\mathcal P}\norm T\le h.
\]
Following the proof of~\cite[Corollary~III.3]{GK}, define
\[
|x|:=\sup_{T\in\mathcal P}\norm{Tx}.
\]
Since $\Id_F\in\mathcal P$, this is an equivalent norm with $\norm x\le|x|\le h\norm x$. For each $T\in\mathcal P$ we have $TT_m\in\mathcal P$. Therefore
\[
|T_m x|\le|x|,\quad |T_m x-x|\le h\norm{T_m x-x}\to0.
\]
Thus $(T_m)$ is a sequence of finite-rank contractions converging pointwise to the identity in the new norm. This proves the MAP for $(F,|\cdot|)$.
\end{proof}

\section*{AI Declaration}

The proof of Theorem~\ref{thm:main} was inspired by ideas from the earlier joint work of three of us (Sun, Wei and Zhang) with  Xu~\cite{SWXZ}. We developed the proof through discussions with GPT-6.3 Astra. We also used the model to refine the arguments and improve the exposition. We take full responsibility for the content of this paper.

\end{document}